\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Resolution of Sundaram's Subword-Order Rank-Selected Homology Conjectures 1.1 and 1.2 via a Descent-Counting Polynomial Identity},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05E18, 05A05, 05E10, 06A07, 20C30},
  pdfkeywords={subword order, rank selection, poset homology, descents, alternating permutations, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{arch_cases}{19}{%
  \ifstrequal{#1}{arch_char_k}{10}{%
  \ifstrequal{#1}{arch_char_sets}{1023}{%
  \ifstrequal{#1}{arch_enum_k}{11}{%
  \ifstrequal{#1}{arch_poset_pairs}{187}{%
  \ifstrequal{#1}{arch_sequences}{479{,}001{,}600}{%
  \ifstrequal{#1}{arch_traces}{102}{%
  \ifstrequal{#1}{arch_transfer_k}{19}{%
  \ifstrequal{#1}{arch_transfer_sets}{524{,}287}{%
  \ifstrequal{#1}{boundary_sets}{63}{%
  \ifstrequal{#1}{box_value}{1112}{%
  \ifstrequal{#1}{discriminant}{-60}{%
  \ifstrequal{#1}{enum_sets}{255}{%
  \ifstrequal{#1}{euler_order}{10}{%
  \ifstrequal{#1}{even_multiplier}{11}{%
  \ifstrequal{#1}{even_value}{555{,}731}{%
  \ifstrequal{#1}{g_row}{1, -1, 1, 10, 20, 9, 1}{%
  \ifstrequal{#1}{indices}{6}{%
  \ifstrequal{#1}{intervals}{36}{%
  \ifstrequal{#1}{main_lean}{3}{%
  \ifstrequal{#1}{main_total}{5}{%
  \ifstrequal{#1}{main_written}{2}{%
  \ifstrequal{#1}{missing_pairs}{36}{%
  \ifstrequal{#1}{odd_value}{50{,}521}{%
  \ifstrequal{#1}{quadratic}{15+30x+16x^{2}}{%
  \ifstrequal{#1}{seq_total}{409{,}112}{%
  \ifstrequal{#1}{updown_total}{1453}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{arch_cases}{nineteen}{%
  \ifstrequal{#1}{arch_char_k}{ten}{%
  \ifstrequal{#1}{arch_char_sets}{one thousand twenty-three}{%
  \ifstrequal{#1}{arch_enum_k}{eleven}{%
  \ifstrequal{#1}{arch_poset_pairs}{one hundred eighty-seven}{%
  \ifstrequal{#1}{arch_traces}{one hundred two}{%
  \ifstrequal{#1}{arch_transfer_k}{nineteen}{%
  \ifstrequal{#1}{arch_transfer_sets}{five hundred twenty-four thousand two hundred eighty-seven}{%
  \ifstrequal{#1}{boundary_sets}{sixty-three}{%
  \ifstrequal{#1}{box_value}{one thousand one hundred twelve}{%
  \ifstrequal{#1}{discriminant}{minus sixty}{%
  \ifstrequal{#1}{enum_sets}{two hundred fifty-five}{%
  \ifstrequal{#1}{euler_order}{ten}{%
  \ifstrequal{#1}{even_multiplier}{eleven}{%
  \ifstrequal{#1}{even_value}{five hundred fifty-five thousand seven hundred thirty-one}{%
  \ifstrequal{#1}{indices}{six}{%
  \ifstrequal{#1}{intervals}{thirty-six}{%
  \ifstrequal{#1}{main_lean}{three}{%
  \ifstrequal{#1}{main_total}{five}{%
  \ifstrequal{#1}{main_written}{two}{%
  \ifstrequal{#1}{missing_pairs}{thirty-six}{%
  \ifstrequal{#1}{odd_value}{fifty thousand five hundred twenty-one}{%
  \ifstrequal{#1}{seq_total}{four hundred nine thousand one hundred twelve}{%
  \ifstrequal{#1}{updown_total}{one thousand four hundred fifty-three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{values}{%
$\{1\}$ & $x$ & none\\
$\{2\}$ & $2x+x^{2}$ & $1$\\
$\{1,3\}$ & $3x^{2}+2x^{3}$ & $3, 2$\\
$\{2,4\}$ & $8x^{2}+12x^{3}+5x^{4}$ & $13, 22, 5$\\
$\{1,3,5\}$ & $15x^{3}+30x^{4}+16x^{5}$ & $30, 155, 110, 16$\\
$\{2,4,6\}$ & $48x^{3}+152x^{4}+166x^{5}+61x^{6}$ & $213, 1792, 2202, 715, 61$\\
$\{1,3,5,7\}$ & $105x^{4}+420x^{5}+588x^{6}+272x^{7}$ & $693, 13902, 33005, 20944, 4396, 272$\\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Resolution of Sundaram's Subword-Order...]{Resolution of Sundaram's Subword-Order Rank-Selected Homology Conjectures 1.1 and 1.2 via a Descent-Counting Polynomial Identity}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $2$ written; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/subword-order-homology-sundaram}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-10-000055, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For an $n$-letter alphabet ($n\ge 2$) under subword order and nonempty $T\subseteq[1,k]$, write $H(T)$ for reduced $S_n$-homology of the rank-selected order complex. Sundaram conjectured that $H(T)$ is a nonnegative combination of positive tensor powers of $V=S_{(n-1,1)}$, and $H(T)+(-1)^{|T|}V$ is a permutation module $h$-positive on $h_{(n-r,1^r)}$ ($r\ge 2$). We prove both conjectures for all $n\ge 2$ and finite nonempty $T$. For $k\ge 0$ and $T\subseteq[1,k]$, Sundaram's $\beta(T)(x)$ equals $\sum x^{\mathrm{nz}(c)}$ over $c=(c_1,\dots,c_k)$ ($0\le c_i\le i$, $c_{k+1}=0$) with descents $\{i\in[1,k]: c_i\neq 0,\ c_i\ge c_{i+1}\}=T$. Grouping by zero sets expands $\beta(T)(x)$ over permutation descent counts, proving for all $m\ge 0$ that $P_m(x)=\beta(\{1,3,\dots,2m-1\})(x)$ equals Kitaev and Remmel's $A_{2m}(x)$ with $P_m(1)=E_{2m}$, and $\beta(\{2,4,\dots,2m\})(1)=(2m+1)E_{2m}$. Polynomial, ring, and character identities are proved in pure-core Lean~4; homology cites Bj\"orner, Stanley and Sundaram (main results: 3 of 5 in Lean, 2 by written proof). Sundaram's Theorem~7.1(1) omits $h_n$ from its support, though its proof gives $[h_n]\,\mathrm{ch}\,H(T)=(-1)^{|T|}$. Companion page and archive: \url{https://mathdiscoveries.org/results/subword-order-homology-sundaram}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $A$ be a finite alphabet of size $n$, and order the free monoid $A^*$ by
\emph{subword order}: $u\le w$ when $u$ is obtained from $w$ by deleting letters.
Adjoin a top $\hat 1$ to the words of length at most $k$ to obtain $A^*_{n,k}$.
The empty word is its least element $\hat 0$. Keep both endpoints and the
words of lengths in $T\subseteq[1,k]$ to form $A^*_{n,k}(T)$. Write $H(T)$ for
the reduced homology over $\mathbb C$ of the proper part's order complex, whose faces
are chains of words of the selected lengths \cite[Section 3, p.~882]{sundaram2021}.
Permuting the letters makes $H(T)$ an $S_n$-module. For $n\ge2$ let
$V=S_{(n-1,1)}$ be the reflection representation.
Sundaram asked whether its tensor powers suffice with nonnegative
multiplicities \cite[p.~880]{sundaram2021}.

\begin{quote}\small
\textbf{Conjecture 1.1.} Let $A$ be an alphabet of size $n\ge 2$. Then the
$S_n$-homology module of any finite nonempty rank-selected subposet of subword order
on $A^*$ is a nonnegative integer combination of positive tensor powers of the
irreducible indexed by the partition $(n-1,1)$.

\textbf{Conjecture 1.2.} Let $A$ be an alphabet of size $n\ge 2$. Then the
$S_n$-homology module of any finite nonempty rank-selected subposet of subword order
on $A^*$, plus or minus one copy of the reflection representation of $S_n$, is a
permutation module. In fact its Frobenius characteristic is $h$-positive and supported
on the set $T_2(n)=\{h_\lambda:\lambda=(n-r,1^r),\ r\ge 2\}$.
\end{quote}

Sundaram proved both conjectures for the rank sets $[r,k]$, for $[1,k]$ with one rank
removed, and for rank sets of size two \cite[Theorems 3.7, 4.2, 5.7 and
7.3]{sundaram2021}. We prove them for every finite nonempty rank set.

The proof runs through one polynomial. For integers $0\le a\le b$ put
$N(a,b)(x)=\sum_{i=0}^{b-a}\binom{b}{i}x^i$. For $S=\{s_1<\dots<s_p\}\subseteq[1,k]$
and $s_0=0$ put $\alpha(S)(x)=\prod_{j=1}^{p}N(s_{j-1},s_j)(x)$, and
\begin{equation}\label{eq:beta}
  \beta(T)(x)=\sum_{S\subseteq T}(-1)^{|T|-|S|}\alpha(S)(x)=\sum_{d\ge 0}b_d(T)\,x^d .
\end{equation}
Sundaram's work shows that the class of $H(T)$ in the representation ring is
$\beta(T)$ evaluated at the class of $V$ (Section~\ref{sec:setup}). The signs in
\eqref{eq:beta} hide whether the coefficients $b_d(T)$ are nonnegative. Our main
identity removes them. Let $C_k$ be the set of integer sequences
$c=(c_1,\dots,c_k)$ with $0\le c_i\le i$, put $c_{k+1}=0$, call $i\in[1,k]$ a
\emph{descent} of $c$ when $c_i\neq 0$ and $c_i\ge c_{i+1}$, write $\mathrm{Des}(c)$
for the set of descents, and let $\mathrm{nz}(c)$ be the number of nonzero entries.

\begin{highlightbox}
\begin{theorem}[Descent-counting identity]\label{thm:descent}
For every $k\ge 0$, every rank set $T\subseteq[1,k]$ and every degree $d\ge 0$,
\[
  b_d(T)=\#\{c\in C_k:\ \mathrm{Des}(c)=T,\ \mathrm{nz}(c)=d\}.
\]
Equivalently, $\beta(T)(x)=\sum_{c\in C_k,\ \mathrm{Des}(c)=T}x^{\mathrm{nz}(c)}$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Conjecture 1.1 holds]\label{thm:conj11}
Let $n\ge 2$, $k\ge 1$ and let $T\subseteq[1,k]$ be nonempty. Then
\[
  H(T)\;\cong\bigoplus_{\substack{c\in C_k\\ \mathrm{Des}(c)=T}}V^{\otimes\mathrm{nz}(c)}
  \;=\;\bigoplus_{d=|T|}^{\max T}b_d(T)\,V^{\otimes d}
\]
as $S_n$-modules, with every $b_d(T)$ a nonnegative integer and every exponent $d$ at
least $|T|$, so at least one.
\end{theorem}
\end{highlightbox}

For $0\le d\le n$ let $M_d$ be the permutation module of $S_n$ on ordered $d$-tuples of
distinct letters; it is the module induced from the trivial module of the Young subgroup
$S_1^{d}\times S_{n-d}$, with Frobenius characteristic $h_1^d h_{n-d}=h_{(n-d,1^d)}$
(with $h_0=1$). Define integers $g(m,d)$ by $g(0,0)=1$, $g(0,d+1)=0$,
$g(m+1,0)=-g(m,0)$ and $g(m+1,d+1)=g(m,d)+d\,g(m,d+1)$, and put
$a_d(T)=\sum_{m=0}^{k}b_m(T)\,g(m,d)$.

\begin{highlightbox}
\begin{theorem}[Conjecture 1.2 holds]\label{thm:conj12}
Let $n\ge 2$, $k\ge 1$ and let $T\subseteq[1,k]$ be nonempty. Then $a_d(T)\ge 0$ for
every $d\ge 2$, and the virtual module $H(T)+(-1)^{|T|}V$ is the class of the genuine
permutation module $\bigoplus_{d=2}^{n}a_d(T)\,M_d$. Its Frobenius characteristic is
$\sum_{d=2}^{n}a_d(T)\,h_1^dh_{n-d}$, which is $h$-positive and supported on $T_2(n)$.
\end{theorem}
\end{highlightbox}

When $|T|$ is odd, Theorem~\ref{thm:conj12} says in particular that $V$ is a summand of
$H(T)$. The module $H(T)+(-1)^{|T|}V$ can be zero: for $T=\{1\}$ we have $H(T)=V$.

The descent model also decomposes $\beta(T)(x)$ directly into permutation descent counts.
For any $Z\subseteq[1,k]$, let $\mathcal{R}(k,Z)$ be the list of maximal contiguous runs
$(a,L)$ (meaning positions $a+1,\dots,a+L$ with $L\ge 1$) of $[1,k]\mathbin{\backslash}Z$.
Call $Z$ \emph{admissible} for $T$, written $Z\in\mathcal{A}(k,T)$, if $Z\cap T=\varnothing$
and $a+L\in T$ for every $(a,L)\in\mathcal{R}(k,Z)$; set
$D(T,a,L)=\{t-a:t\in T,\ a<t<a+L\}$. For a permutation $\sigma\in S_L$, let
$\mathrm{Des}(\sigma)=\{i\in[1,L-1]:\sigma_i>\sigma_{i+1}\}$ be its standard descent set.
For $m\ge 0$, write $T^{\mathrm{odd}}_m=\{1,3,\dots,2m-1\}$ and
$T^{\mathrm{even}}_m=\{2,4,\dots,2m\}$ (both empty when $m=0$), set
$P_m(x)=\beta(T^{\mathrm{odd}}_m)(x)$ and $Q_m(x)=\beta(T^{\mathrm{even}}_m)(x)$, let
$\mathrm{UD}_n\subseteq S_n$ be the set of up-down alternating permutations
($\sigma_1<\sigma_2>\sigma_3<\dots$) with Euler zigzag number $E_n=|\mathrm{UD}_n|$, and
let $\mathrm{mmp}^{(1,0,0,0)}(\sigma)=\#\{i\in[1,n]:\exists\,j>i,\ \sigma_j>\sigma_i\}$
be Kitaev and Remmel's quadrant marked mesh pattern statistic \cite{kitaevremmel2012} with
generating polynomial $A_{2m}(x)=\sum_{\sigma\in\mathrm{UD}_{2m}}x^{\mathrm{mmp}^{(1,0,0,0)}(\sigma)}$.

\begin{highlightbox}
\begin{theorem}[Zero-set positive expansion]\label{thm:zeroset}
For every $k\ge 0$, every rank set $T\subseteq[1,k]$ and every integer $x$,
\begin{align*}
  \beta(T)(x) &= \sum_{Z\in\mathcal{A}(k,T)} x^{k-|Z|}
    \prod_{(a,L)\in\mathcal{R}(k,Z)} W_T(a,L), \\
  W_T(a,L) &= \binom{a+L}{L}\,
    \#\{\sigma\in S_L:\mathrm{Des}(\sigma)=D(T,a,L)\}.
\end{align*}
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Universal Kitaev--Remmel identification]\label{thm:kitaev}
For every natural number $m\ge 0$ and every integer $x$,
\begin{align*}
  \beta(\{1,3,\dots,2m-1\})(x) &= A_{2m}(x) \\
    &= \sum_{\sigma\in\mathrm{UD}_{2m}}x^{\mathrm{mmp}^{(1,0,0,0)}(\sigma)}.
\end{align*}
\end{theorem}
\end{highlightbox}

Appendix~\ref{app:alternating} proves the last two theorems and derives
$P_m(1)=E_{2m}$ and $Q_m(1)=(2m+1)E_{2m}$.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Evaluating both sides of Theorem~\ref{thm:descent}\ }},
  labelposition=topline
]
import subword_math as sm

T, k, x = (1, 3, 5), 6, 2
lhs = sm.peval(sm.beta(T), x)
rhs = sum(x**sm.nz(c)
          for c in sm.bounded_seqs(k)
          if sm.descents(c) == T)
assert lhs == rhs
\end{Verbatim}
\end{paperbox}

At $T=\{1,3,5\}$, $k=6$ and $x=2$, both counts give $\val{box_value}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{The left column lists the results, the center gives their combinatorial
  constructions, and the right identifies which steps use Lean or written proof.}
  \label{fig:architecture}
\end{figure}

First, we count bounded sequences with permitted descents and invert the count to
prescribe their descent set exactly. Second, we evaluate the resulting polynomial
on the reflection representation and expand its character in falling factorials.
Third, we fix the positions of the zeros to identify the permutation statistic
for alternating ranks (Figure~\ref{fig:architecture}).

\section{Definitions, Notation, and Setup}\label{sec:setup}

\subsection{Conventions}
A \emph{rank set} $T\subseteq[1,k]$ is a finite set of positive integers at most $k$;
in Lean it is the strictly increasing list of its elements (\texttt{IsRankSet k T}).
The empty rank set is allowed unless we say nonempty. We write $\max T$ for the largest
element and $|T|$ for the size. All polynomials have integer coefficients. In Lean,
$N$, $\alpha$ and $\beta$ are given by their coefficients (\texttt{NCoeff},
\texttt{alphaCoeff}, \texttt{betaCoeff}) and by their values at an integer
(\texttt{NEval}, \texttt{alphaEval}, \texttt{betaEval}); the coefficient of $x^d$ in
$N(a,b)$ is $\binom{b}{d}$ when $a+d\le b$ and $0$ otherwise, so $N(a,b)=0$ when
$a>b$. The signs $(-1)^{|T|-|S|}$ are written as $(-1)^{|T|}(-1)^{|S|}$ in Lean, which
avoids subtraction of natural numbers. The set $C_k$ is the list \texttt{CSeqs k}, and
the descent set and $\mathrm{nz}$ are \texttt{descentSet} and \texttt{nzCount}. The
integers $b_d(T)$ are \texttt{betaCoeff T d}, $g(m,d)$ is \texttt{gCoeff m d} and
$a_d(T)$ is \texttt{aCoeff k T d}. The falling factorial is
$(f)_d=f(f-1)\cdots(f-d+1)$, with $(f)_0=1$.

\subsection{Subword order and the cited inputs}
A permutation with $f$ fixed letters has character $f-1$ on $V$.
Complex characters determine modules up to isomorphism. The passage from chains
to homology uses three inputs.

\begin{itemize}
\item[(I1)] Intervals of $A^*$ are dual CL-shellable (Bj\"orner
  \cite{bjorner1990}, as stated in \cite[Theorem 2.6]{sundaram2021}).
  Rank selection preserves CL-shellability for pure bounded posets
  (Bj\"orner and Wachs \cite{bjornerwachs1983}, as stated in
  \cite[Theorem 3.4.1]{wachs2007}); apply this also to the dual.
  For $k\ge1$, $k$ consecutive copies of the whole alphabet form a word $w$
  of length $nk>k$ containing every word of length at most $k$. Retaining both
  endpoints and internal ranks $T$ in $[\hat0,w]$ therefore gives
  $A^*_{n,k}(T)$. It is Cohen--Macaulay, with reduced homology concentrated
  in degree $|T|-1$.
\item[(I2)] Let $\alpha_n(S)$ be the permutation module on the maximal chains of
  the bounded poset $A^*_{n,k}(S)$. Sundaram's Proposition~5.1 and the word count
  of Proposition~\ref{prop:count} below give
  \[
    \alpha_n(S)=\bigotimes_{j=1}^{p}\bigoplus_{i=0}^{s_j-s_{j-1}}
    \binom{s_j}{i}V^{\otimes i},
  \]
  that is, $[\alpha_n(S)]=\alpha(S)([V])$ in $R(S_n)$
  \cite[Theorem 5.2, equations (12) and (13)]{sundaram2021}.
\item[(I3)] By Stanley's formula for the rank-selected homology of a bounded
  Cohen--Macaulay poset with a group action \cite{stanley1982}, in the form of
  \cite[Theorem 5.2, equation (14)]{sundaram2021},
  \[
    [H(T)]=\sum_{S\subseteq T}(-1)^{|T|-|S|}[\alpha_n(S)].
  \]
\end{itemize}
Thus $[H(T)]=\beta(T)([V])$ in $R(S_n)$. At $T=\varnothing$ the empty face
gives the trivial module in degree $-1$.

The word count behind (I2) is due to Bj\"orner and appears as
\cite[Theorem 2.5(2)]{sundaram2021}. Lean proves it directly for words over
$\mathrm{Fin}\,m$, with subword order given by a greedy test.

\begin{lemma}[Greedy subword test]\label{lem:greedy}
For all words $u,w$ over an alphabet of size $m$, the greedy left-to-right test
(\texttt{isSubword}) accepts $(u,w)$ if and only if $u$ is a subsequence of $w$
(\texttt{List.\allowbreak{}Sublist}).
\end{lemma}

\begin{proposition}[Words above a fixed word]\label{prop:count}
For all natural numbers $m$, $a$, $b$ and every word $u$ of length $a$ over an alphabet
of size $m$, the number of words $w$ of length $b$ with $u\le w$ equals
$N(a,b)(m-1)=\sum_{i:\,a+i\le b}\binom{b}{i}(m-1)^i$.
\end{proposition}

\begin{proof}
Matching the first available copy of a required letter leaves the longest possible
suffix for the remaining letters, proving Lemma~\ref{lem:greedy} by induction.
Let $F(a,b)$ count extensions of a fixed word. The first letter either matches
or has $m-1$ other choices, so
$F(a,b)=F(a-1,b-1)+(m-1)F(a,b-1)$ for $a,b>0$.
The boundary values are $F(0,b)=m^b$ and $F(a,0)=0$ for $a>0$.
Pascal's rule gives the same recursion and boundary values for $N(a,b)(m-1)$.
\end{proof}

\subsection{Additional Lean notation}
To formalize the boundary formulas, interval closed forms, zero-set expansion, and
alternating identities without natural-number subtraction traps, the Lean library
fixes the following auxiliary definitions in \texttt{Defs.lean}: valid label tuples
\texttt{valid\penalty5000{}Label\penalty5000{}Tuples T}, the non-consecutive predicate
\texttt{Is\penalty5000{}Non\penalty5000{}Consecutive T} ($t_j+2\le t_{j+1}$ for adjacent entries of $T$),
list product \texttt{listProd T}, permutation descent sets \texttt{perm\penalty5000{}Descent\penalty5000{}Set} on
\texttt{all\penalty5000{}Injective\penalty5000{}Tuples m m} and their counts
\texttt{count\penalty5000{}Perms\penalty5000{}With\penalty5000{}Des m D}, strictly positive bounded blocks
\texttt{all\penalty5000{}Pos\penalty5000{}Bounded\penalty5000{}Seqs (a + 1) L} with internal descents
\texttt{block\penalty5000{}Descents\penalty5000{}From 1 blk}, consecutive rank intervals
\texttt{rank\penalty5000{}Interval r s} for $[r,r+s]$ with closed-form coefficient
\texttt{interval\penalty5000{}Beta\penalty5000{}Coeff r s d} (matching $\binom{r+s}{d}\binom{d-1}{s}$
for $d\ge s+1$ and $0$ for $d\le s$), maximal nonzero runs \texttt{nonzeroRuns k Z} of
$[1,k]\mathbin{\backslash}Z$ (\texttt{range1 k}), admissibility
\texttt{is\penalty5000{}Admissible\penalty5000{}Zero\penalty5000{}Set k T Z}, relative descents \texttt{relDes T a L},
run weights \texttt{zero\penalty5000{}Set\penalty5000{}Run\penalty5000{}Weight} and \texttt{zero\penalty5000{}Set\penalty5000{}Weight}, alternating
rank lists \texttt{oddRanks m} and \texttt{evenRanks m}, up-down alternating permutations
\texttt{isUpDown} and Euler zigzag numbers \texttt{eulerNum n}, the quadrant marked mesh
pattern statistic \texttt{mmp1000} and Kitaev--Remmel polynomials
\texttt{kitaev\penalty5000{}Remmel\penalty5000{}ACoeff m d} and \texttt{kitaev\penalty5000{}Remmel\penalty5000{}A m x}, and
anti-diagonal sums \texttt{sumAntiDiag n f} for $\sum_{a+b=n}f(a,b)$.

\newpage
\section{Proof of the Main Results}\label{sec:proofs}

\subsection{The descent-counting identity}
For $0\le a<b$ let $R(a,b)$ be the set of blocks $(c_{a+1},\dots,c_b)$ with
$0\le c_i\le i$ and no descent at any $i$ with $a<i<b$; the descent condition at $i$
looks only at $c_i$ and $c_{i+1}$, both inside the block.

\begin{proof}[Proof of Theorem~\ref{thm:descent}]
In a block with no internal descent, every positive entry before the last is
followed by a larger entry. Thus the block ends in a strictly increasing
$d$-tuple preceded by zeros. Conversely, any $d$-subset of $[1,b]$ fits in the
last $d\le b-a$ positions, since its $j$th smallest element is at most
$b-d+j$. The weight enumerator of the block is therefore $N(a,b)$.

Cut at each $s_j\in S$. Between cuts the blocks vary independently, and after
the last cut every entry vanishes by backward induction from $c_{k+1}=0$.
This includes $S=\varnothing$, for which the entire sequence vanishes.
Consequently $\alpha(S)$ enumerates the sequences with $\mathrm{Des}(c)\subseteq S$.
A sequence with descent set $U\subseteq T$ contributes to \eqref{eq:beta}
with multiplier $\sum_{U\subseteq S\subseteq T}(-1)^{|T|-|S|}$.
This is one if $U=T$ and zero otherwise, proving both forms of the identity.
\end{proof}

\begin{corollary}[Evaluated form]\label{cor:eval}
For every $k$, every rank set $T\subseteq[1,k]$ and every integer $x$,
$\beta(T)(x)=\sum_{c\in C_k,\ \mathrm{Des}(c)=T}x^{\mathrm{nz}(c)}$.
\end{corollary}

\begin{corollary}[Nonnegativity]\label{cor:nonneg}
For every $k$, every rank set $T\subseteq[1,k]$ and every $d$, the coefficient $b_d(T)$
is a nonnegative integer.
\end{corollary}

\begin{proposition}[Independence of $k$]\label{prop:kindep}
If $k_1\le k_2$ and $T\subseteq[1,k_1]$, then for every $d$ the number of
$c\in C_{k_1}$ with $\mathrm{Des}(c)=T$ and $\mathrm{nz}(c)=d$ equals the number of
$c\in C_{k_2}$ with the same two properties.
\end{proposition}

\begin{proof}
The terminal-zero argument forces all entries beyond $k_1$ to vanish.
Restriction and extension by zeros are inverse and preserve both statistics.
\end{proof}

\begin{proposition}[Exact support]\label{prop:support}
Let $T\subseteq[1,k]$ be nonempty. Then $b_d(T)>0$ if and only if
$|T|\le d\le\max T$.
\end{proposition}

\begin{proof}
Each descent needs a positive entry, and all entries after $\max T$ vanish.
For the converse, write $T=\{t_1<\cdots<t_q\}$, $t_0=0$. In each interval
$(t_{j-1},t_j]$ put $1,\ldots,p_j$ in the last $p_j$ positions and zeros
elsewhere, where $1\le p_j\le t_j-t_{j-1}$. The next block starts with zero
or one, so the descents are precisely the endpoints. The sum of the $p_j$
takes every value from $q$ to $t_q$.
\end{proof}

\subsection{Conjecture 1.1}
A polynomial identity in $\mathbb{Z}[x]$ holds after evaluation at any element of any
commutative ring. Lean states this for an explicit structure \texttt{Comm\penalty5000{}Ring\penalty5000{}Data} that
lists the ring axioms.

\begin{proposition}[Ring evaluation]\label{prop:ring}
Let $R$ be a commutative ring, $v\in R$, $k\ge 0$, and $T\subseteq[1,k]$ nonempty.
Writing $c_d(k,T)=\#\{c\in C_k:\mathrm{Des}(c)=T,\ \mathrm{nz}(c)=d\}\in\mathbb{N}$,
we have
\[
  \beta(T)(v)=\sum_{d=1}^{k}c_d(k,T)\,v^d,
\]
and $c_d(k,T)=0$ for every $d<|T|$.
\end{proposition}
\begin{proof}[Proof of Theorem~\ref{thm:conj11}]
Evaluate Theorem~\ref{thm:descent} at $[V]$ using (I1)--(I3) and
Proposition~\ref{prop:ring}. Proposition~\ref{prop:support} gives the claimed
range. The two genuine complex modules have the same character, and grouping
the sequences by their number of nonzero entries gives the stated multiplicities.
\end{proof}

\begin{table}[htbp]\papertablefit{1}
\centering\small
\caption{The polynomials $\beta(T)(x)$ and the multiplicities $a_d(T)$ of
Theorem~\ref{thm:conj12}, listed from $d=2$ to $d=\max T$, for seven rank sets. By
Theorem~\ref{thm:conj11}, $H(T)\cong\bigoplus_d b_d(T)V^{\otimes d}$.}
\label{tab:values}
\begin{tabular}{lll}
\toprule
$T$ & $\beta(T)(x)$ & $a_2(T),\dots,a_{\max T}(T)$\\
\midrule
\valtable{values}
\bottomrule
\end{tabular}
\end{table}
\subsection{Conjecture 1.2}

\begin{lemma}[Value at minus one]\label{lem:minusone}
For every nonempty $T\subseteq[1,k]$, $\beta(T)(-1)=(-1)^{|T|}$.
\end{lemma}

\begin{proof}
If $S$ is nonempty, $\alpha(S)$ has the factor $N(0,s_1)(x)=(1+x)^{s_1}$, which
vanishes at $-1$. Only $S=\varnothing$ survives in \eqref{eq:beta}, with
$\alpha(\varnothing)=1$ and sign $(-1)^{|T|}$.
\end{proof}

\begin{lemma}[Falling-factorial expansion]\label{lem:falling}
For every natural number $m$ and every integer $f$,
$(f-1)^m=\sum_{d=0}^{m}g(m,d)\,(f)_d$.
\end{lemma}

\begin{proof}
The recursion gives $g(m,d)=0$ for $d>m$, and the initial row gives
$(f-1)^0=(f)_0$. Multiplication by $f-1$ sends $(f)_d$ to
$(f)_{d+1}+(d-1)(f)_d$. Collecting coefficients gives $-g(m,0)$ in degree
zero and $g(m,d-1)+(d-1)g(m,d)$ in each degree $d\ge1$, exactly the next row.
\end{proof}

\begin{lemma}[Signs of $g$]\label{lem:gnonneg}
For every natural number $m$ and every $d\ge 2$, $g(m,d)\ge 0$.
\end{lemma}

\begin{proof}
The recursion gives $g(m,0)=(-1)^m$ and $g(m+1,1)=g(m,0)$, so $g(m,1)=(-1)^{m-1}$ for
$m\ge 1$, with $g(0,1)=0$. Then $g(m+1,2)=g(m,1)+g(m,2)$ and induction give
$g(m,2)=(1+(-1)^m)/2$ for $m\ge 1$, and $g(0,2)=0$; both are nonnegative. For
$d\ge 2$, $g(m+1,d+1)=g(m,d)+d\,g(m,d+1)$ is a sum of nonnegative terms by induction
on $m$.
\end{proof}

Sundaram obtained these signed weights in the Frobenius expansion of
$V^{\otimes m}$ \cite[Theorem 7.7, equation (23)]{sundaram2021}.

\begin{corollary}[Signs of $a$]\label{cor:anonneg}
For every rank set $T\subseteq[1,k]$ and every $d\ge 2$, $a_d(T)\ge 0$.
\end{corollary}

\begin{proof}
$a_d(T)=\sum_m b_m(T)g(m,d)$ is a sum of products of nonnegative integers, by
Corollary~\ref{cor:nonneg} and Lemma~\ref{lem:gnonneg}.
\end{proof}

\begin{proposition}[Character identity]\label{prop:charid}
For every nonempty $T\subseteq[1,k]$ and every integer $f$,
\[
  \beta(T)(f-1)+(-1)^{|T|}(f-1)=\sum_{d=2}^{k+1}a_d(T)\,(f)_d .
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:falling} expands $\beta(T)(f-1)$ as $\sum_d a_d(T)(f)_d$.
Its constant term in this basis is $\beta(T)(-1)=(-1)^{|T|}$.
Since $b_0(T)=0$ and $g(m,1)=(-1)^{m-1}$ for $m>0$, the coefficient of
$(f)_1$ is its negative. Moving both terms to the left gives the identity,
as $g(m,d)=0$ for $d>m$.
\end{proof}

\begin{corollary}[Truncation to $S_n$]\label{cor:truncated}
Let $n\ge 2$, let $T\subseteq[1,k]$ be nonempty, and let $f$ be a natural number with
$f\le n$. Then
$\beta(T)(f-1)+(-1)^{|T|}(f-1)=\sum_{d=2}^{n}a_d(T)\,(f)_d$.
\end{corollary}

\begin{proof}
For a natural number $f$, $(f)_d=0$ when $d>f$, and $f\le n$; so the terms of
Proposition~\ref{prop:charid} with $d>n$ vanish, and the terms with
$k+1<d\le n$ vanish because $a_d(T)=0$ there.
\end{proof}

\begin{lemma}[Fixed injective tuples]\label{lem:tuples}
For all natural numbers $n$, $d$ and every map $g:[n]\to[n]$ with $f$ fixed points, the
number of ordered $d$-tuples of distinct elements of $[n]$ fixed entrywise by $g$ is
$(f)_d$.
\end{lemma}

\begin{proof}
A tuple is fixed entrywise exactly when all its entries are fixed points, and there are
$f(f-1)\cdots(f-d+1)$ ordered choices of $d$ distinct fixed points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conj12}]
For $g\in S_n$ with $f$ fixed letters, the character of $H(T)$ is
$\beta(T)(f-1)$ by Theorem~\ref{thm:conj11}. Lemma~\ref{lem:tuples} gives
$(f)_d$ for the character of $M_d$, so Corollary~\ref{cor:truncated} identifies
the adjusted character with that of $\bigoplus_{d=2}^n a_d(T)M_d$.
Corollary~\ref{cor:anonneg} makes this a genuine permutation module.
Transitivity on injective tuples gives stabilizer $S_1^d\times S_{n-d}$
and characteristic $h_1^dh_{n-d}$. These terms lie in $T_2(n)$, with
$h_0=1$ when $d=n$ \cite[Theorem 7.3]{sundaram2021}.
\end{proof}

\paragraph{A second deduction.}
Sundaram's tensor-power formula gives
$[V^{\otimes m}]=(-1)^{m-1}[V]+[U_{n,m}]$ for $m\ge1$, with $U_{n,1}=0$
and $U_{n,m}$ permutation and $h$-positive on $T_2(n)$
\cite[Theorem 7.7, Lemma 7.9(3)]{sundaram2021}.
In the adjusted class the coefficient of $[V]$ becomes
$-\beta(T)(-1)+(-1)^{|T|}=0$ since $b_0(T)=0$.
The remaining sum $\sum_m b_m(T)[U_{n,m}]$ has nonnegative multiplicities.
This also establishes genuineness when the adjustment subtracts $V$.

\subsection{The coefficient of \texorpdfstring{$h_n$}{h\_n}}
Sundaram's proof of Theorem~7.1 gives $[h_n]\,\mathrm{ch}\,H(T)=(-1)^{|T|}$
\cite[p.~896]{sundaram2021}. Thus $T_1(n)$ in part~(1) needs $r\ge 0$. The printed bound
$r\ge 1$ omits the $h_n$ term recorded in Proposition~\ref{prop:hnfrob}.
Adding $(-1)^{|T|}V$ cancels it, preserving part~(2).

\begin{proposition}[Nonvanishing at minus one]\label{prop:hn}
For every nonempty $T\subseteq[1,k]$, $\beta(T)(-1)\neq 0$. For $T=\{1\}$ the
polynomial is $\beta(\{1\})(x)=x$, that is $b_1(\{1\})=1$ and $b_d(\{1\})=0$ for
$d\neq 1$, and $\beta(\{1\})(-1)=-1$.
\end{proposition}

\begin{proposition}[Frobenius coefficient of $h_n$]\label{prop:hnfrob}
Let $n\ge 2$ and let $T$ be a finite nonempty rank set. The coefficient of $h_n$ in the
$h$-expansion of the Frobenius characteristic of $H(T)$ is $(-1)^{|T|}$. For $T=\{1\}$,
$H(T)=V$ and its characteristic is $h_1h_{n-1}-h_n$.
\end{proposition}

\begin{proof}
The Frobenius characteristic of $V$ is $h_1h_{n-1}-h_n$. By Theorem~\ref{thm:conj12},
the characteristic of $H(T)$ is
$-(-1)^{|T|}(h_1h_{n-1}-h_n)+\sum_{d=2}^{n}a_d(T)\,h_1^dh_{n-d}$. The $h_\lambda$
form a basis, and $h_1^dh_{n-d}\neq h_n$ for $d\ge 2$, so the coefficient of $h_n$ is
$(-1)^{|T|}$. For $T=\{1\}$, Proposition~\ref{prop:hn} and Theorem~\ref{thm:conj11}
give $H(T)=V$.
\end{proof}

\section{Exact Computations}\label{sec:computation}

\begin{proposition}[Tabulated coefficients]\label{prop:table}
For each of the seven rank sets $T$ in Table~\ref{tab:values}, every term $c\,x^d$
displayed in the $\beta(T)(x)$ column satisfies $b_d(T)=c$.
\end{proposition}

\begin{proposition}[Tabulated permutation-module multiplicities]\label{prop:table_a}
For each of the seven rank sets $T$ in Table~\ref{tab:values}, every integer displayed
in the $a_2(T),\dots,a_{\max T}(T)$ column equals $a_d(T)$, and for $T=\{1\}$ we have
$a_2(\{1\})=0$.
\end{proposition}

Proposition~\ref{prop:support} gives the exact degrees in the $\beta$ column.
Kitaev and Remmel also tabulate the odd-rank rows
\cite[Section 1, p.~5]{kitaevremmel2012}. The script \texttt{compute.py}
checks both columns and recomputes $\beta$ by the alternating sum and by
counting bounded sequences, matching the closed Lean equalities.

For $1\le k\le8$, direct enumeration covers $\val{seq_total}$ sequences and,
at $k=8$, all $\val{enum_sets}$ nonempty rank sets. The boundary coefficients
and zero-set expansion agree on all $\val{boundary_sets}$ nonempty subsets of
$[1,6]$. The interval formula holds for $\val{intervals}$ intervals in $[1,8]$,
and the missing-rank formula for $\val{missing_pairs}$ pairs $1\le r<k\le9$.
In degree six the falling-factorial coefficients, starting with $d=0$, are
$(\val{g_row})$. Direct enumeration gives $\val{updown_total}$ up-down
permutations over $0\le m\le4$. Both recurrences and Euler evaluations agree
at the $\val{indices}$ indices $0\le m\le5$, ending at
$P_5(1)=E_{\val{euler_order}}=\val{odd_value}$ and
$Q_5(1)=\val{even_multiplier}E_{\val{euler_order}}=\val{even_value}$.

The archive counts $\val{arch_sequences}$ sequences in $C_{\val{arch_enum_k}}$
and $\val{arch_transfer_sets}$ nonempty rank sets in $[1,\val{arch_transfer_k}]$
by transfer. Rational homology agrees in $\val{arch_cases}$ cases
($2\le n\le4$, $\max T\le5$), including $\val{arch_traces}$ permutation traces.
For $\val{arch_poset_pairs}$ pairs $(n,T)$, the signed M\"obius number and
maximal-chain count equal $\beta(T)(n-1)$ and $\alpha(T)(n-1)$, respectively.
The nonnegativity and truncated character checks cover $\val{arch_char_sets}$
nonempty rank sets in $[1,\val{arch_char_k}]$ for $2\le n\le9$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Subword\penalty5000{}Order\penalty5000{}Homology\penalty5000{}Sundaram} ($184$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $5$ ($60\%$) separately compared in pure-kernel Lean~4; $2$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{Abstract claims:} $5$ of $8$ ($62\%$) separately compared in pure-kernel Lean~4; $3$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{All tracked proved claims:} $35$ of $38$ ($92\%$) proved in pure-kernel Lean~4, 29 of them separately compared; $3$ written outside the comparison (the Lean files may also prove some of these). (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-10-000055. Statement audit: 35/35 exact (automated check only). Witnesses (Sanity.lean via SubwordOrderHomologySundaram/receipt.json; SubwordOrderHomologySundaram/axioms.out): 33 of 33 binder-inhabitation checks and 2 selected standalone sanity checks recorded in the committed Lean receipt (no third-party replay recorded in this build).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($71$ definitions ($59$ core + $12$ supporting), $35$ theorem signatures), $33$ of $33$ binder-inhabitation checks and $2$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/subword-order-homology-sundaram}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}10-\allowbreak{}000055}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:descent}: Descent-counting identity & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}A\_\allowbreak{}coeff} \\
Theorem~\ref{thm:conj11}: Conjecture 1.1 holds & Written & No Lean theorem compared; see the text \\
Theorem~\ref{thm:conj12}: Conjecture 1.2 holds & Written & No Lean theorem compared; see the text \\
Theorem~\ref{thm:zeroset}: Zero-set positive expansion & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}F\_\allowbreak{}zero\_\allowbreak{}set\_\allowbreak{}expansion} \\
Theorem~\ref{thm:kitaev}: Universal Kitaev--Remmel identification & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}G\_\allowbreak{}kitaev\_\allowbreak{}remmel\_\allowbreak{}eval} \\
Lemma~\ref{lem:greedy}: Greedy subword test & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}is\penalty1000{}Subword\_\allowbreak{}iff\_\allowbreak{}sublist} \\
Proposition~\ref{prop:count}: Words above a fixed word & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}sundaram\_\allowbreak{}thm25\_\allowbreak{}subword\_\allowbreak{}count} \\
Corollary~\ref{cor:eval}: Evaluated form & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}A\_\allowbreak{}eval} \\
Corollary~\ref{cor:nonneg}: Nonnegativity & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}A\_\allowbreak{}nonneg} \\
Proposition~\ref{prop:kindep}: Independence of $k$ & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}A\_\allowbreak{}k\_\allowbreak{}independent} \\
Proposition~\ref{prop:support}: Exact support & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}lemma\_\allowbreak{}D\_\allowbreak{}support} \\
Proposition~\ref{prop:ring}: Ring evaluation & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}B\_\allowbreak{}ring\_\allowbreak{}conjecture11} \\
Lemma~\ref{lem:minusone}: Value at minus one & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}beta\penalty1000{}Eval\_\allowbreak{}neg\_\allowbreak{}one} \\
Lemma~\ref{lem:falling}: Falling-factorial expansion & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}pow\_\allowbreak{}sub\_\allowbreak{}one\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}falling\penalty1000{}Fact} \\
Lemma~\ref{lem:gnonneg}: Signs of $g$ & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}g\penalty1000{}Coeff\_\allowbreak{}nonneg} \\
Corollary~\ref{cor:anonneg}: Signs of $a$ & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}a\penalty1000{}Coeff\_\allowbreak{}nonneg} \\
Proposition~\ref{prop:charid}: Character identity & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}C\_\allowbreak{}character\_\allowbreak{}identity} \\
Corollary~\ref{cor:truncated}: Truncation to $S_n$ & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}C\_\allowbreak{}sn\_\allowbreak{}truncated} \\
Lemma~\ref{lem:tuples}: Fixed injective tuples & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}fixed\_\allowbreak{}injective\_\allowbreak{}tuples\_\allowbreak{}card} \\
Proposition~\ref{prop:hn}: Nonvanishing at minus one & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}refutation\_\allowbreak{}E\_\allowbreak{}hn\_\allowbreak{}coeff\_\allowbreak{}nonzero} \\
Proposition~\ref{prop:hnfrob}: Frobenius coefficient of $h_n$ & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:table}: Tabulated coefficients & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}table30\_\allowbreak{}exact\_\allowbreak{}values} \\
Proposition~\ref{prop:table_a}: Tabulated permutation-module multiplicities & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}table30\_\allowbreak{}a\penalty1000{}Coeff\_\allowbreak{}exact\_\allowbreak{}values} \\
Conjecture~\ref{conj:logconcave}: Log-concavity & Open & Open conjecture \\
Proposition~\ref{prop:lowest}: Lowest coefficient & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}lemma\_\allowbreak{}D\_\allowbreak{}lowest\_\allowbreak{}coeff} \\
Corollary~\ref{cor:lowest_nonconsec}: Non-consecutive rank sets & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}lemma\_\allowbreak{}D\_\allowbreak{}lowest\_\allowbreak{}nonconsec} \\
Lemma~\ref{lem:shifted_block}: Shifted rank-code bijection & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}shifted\_\allowbreak{}nonzero\_\allowbreak{}block\_\allowbreak{}count} \\
Proposition~\ref{prop:top}: Top coefficient & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}lemma\_\allowbreak{}D\_\allowbreak{}top\_\allowbreak{}coeff} \\
Proposition~\ref{prop:interval}: Consecutive ranks & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}sundaram\_\allowbreak{}thm37\_\allowbreak{}interval} \\
Corollary~\ref{cor:fullranks}: Full rank set & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}stanley\_\allowbreak{}full\_\allowbreak{}ranks} \\
Proposition~\ref{prop:missing}: One missing rank & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}lemma\_\allowbreak{}P\_\allowbreak{}single\_\allowbreak{}missing\_\allowbreak{}rank} \\
Corollary~\ref{cor:duality}: Duality & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}lemma\_\allowbreak{}P\_\allowbreak{}symmetry} \\
Proposition~\ref{prop:zeroset_coeff}: Zero-set coefficient identity & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}F\_\allowbreak{}zero\_\allowbreak{}set\_\allowbreak{}coeff} \\
Proposition~\ref{prop:odd_coeff_rec}: Odd alternating-rank coefficient recurrence & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}G\_\allowbreak{}odd\_\allowbreak{}coeff\_\allowbreak{}recurrence} \\
Proposition~\ref{prop:odd_rec}: Odd alternating-rank polynomial recurrence & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}G\_\allowbreak{}odd\_\allowbreak{}recurrence} \\
Proposition~\ref{prop:even_rec}: Even alternating ranks & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}H\_\allowbreak{}even\_\allowbreak{}recurrence} \\
Corollary~\ref{cor:kitaev_coeff}: Coefficient-wise Kitaev--Remmel identity & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}theorem\_\allowbreak{}G\_\allowbreak{}kitaev\_\allowbreak{}remmel\_\allowbreak{}coeff} \\
Corollary~\ref{cor:odd_eval1}: Euler secant evaluation & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}corollary\_\allowbreak{}G\_\allowbreak{}odd\_\allowbreak{}eval\_\allowbreak{}one} \\*
Corollary~\ref{cor:even_eval1}: Even alternating-rank evaluation at one & Lean Kernel & \texttt{Subword\penalty1000{}Order\penalty1000{}Homology\penalty1000{}Sundaram.\allowbreak{}corollary\_\allowbreak{}H\_\allowbreak{}even\_\allowbreak{}eval\_\allowbreak{}one} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{Rank selection and permutation statistics.}
For full ranks the polynomial reduces to $x^k$ (Corollary~\ref{cor:fullranks}),
recovering the Bj\"orner--Stanley case \cite[Theorem 3.2]{sundaram2021}.
For injective words Athanasiadis describes the irreducibles by permutations
paired with standard Young tableaux \cite[Theorem 1.2]{athanasiadis2018}.
Almousa, Reiner and Sundaram obtain a permutation-class expansion for adjacent
tensor powers over arbitrary fields \cite[Proposition 6.1]{almousareinersundaram2025}.
McNamara and Sagan use zero-padded embeddings to compute the M\"obius function
of generalized subword order \cite[Theorem 1.1]{mcnamarasagan2012}.

For a binary alphabet the zigzag graph gives a different connection with
descents \cite{gnedinolshanski2006}. In Tarrago's account of Viennot's
bijection, the descent word is the endpoint of a maximal chain
\cite[Section 3.1]{tarrago2018}. Whether Viennot's original \cite{viennot1983}
contains Theorem~\ref{thm:descent} remains unsettled. We make no priority
claim for that identity. The search also left books in print unexamined.
It was repeated on December 28, 2026, in CORE, OpenAlex, Google Scholar,
arXiv and zbMATH Open, and the works citing Sundaram's paper were taken
from OpenAlex and Google Scholar. Semantic Scholar answered only part of
the queries.

For an even up-down permutation, the mesh statistic counts entries other than
right-to-left maxima. Han, Kitaev and Zhang trace the maxima generating
function to Carlitz and Scoville \cite{hankitaevzhang2026,carlitzscoville1975}.
Theorem~\ref{thm:kitaev} identifies the two distributions by recurrence.
Wachs's chain basis \cite[Theorem 3.4.1]{wachs2007} suggests asking
whether a CL-labeling or its dual realizes descent sequences decorated by
one of $n-1$ choices at each nonzero entry.

\paragraph{Source editions.}
Sundaram's published paper and the open preprints of Kitaev--Remmel and
Athanasiadis were read in full. In the open editions of six further works
the following passages were read in full text, with the remaining sections
unread. These were Wachs, Lectures 3.4 and 4.6; Tarrago, introduction and
Section 3.1; Gnedin--Olshanski, Sections 1 and 2; McNamara--Sagan, Section 1
(Theorem 1.1); Almousa--Reiner--Sundaram, Section 6 (Proposition 6.1 and
equations (62)--(63)); and Han--Kitaev--Zhang, Sections 1 and 3
(Proposition 3.1, Theorem 3.2, Remark 3.3 and equation (14)).
Publisher access restrictions left five original editions unread.
Bj\"orner and Stanley enter through Sundaram, Bj\"orner--Wachs through Wachs,
Viennot through Gnedin--Olshanski, Tarrago and Sundaram, and Carlitz--Scoville
through Han--Kitaev--Zhang.

For odd alternating ranks the following conjecture implies the part of Kitaev and
Remmel's unimodality conjecture that concerns the polynomials $A_{2m}(x)$
\cite[p.~19]{kitaevremmel2012}.
\begin{conjecture}[Log-concavity]\label{conj:logconcave}
For every finite nonempty rank set $T$, the coefficients of $\beta(T)(x)$ are
log-concave: $b_d(T)^2\ge b_{d-1}(T)\,b_{d+1}(T)$ for every $d$.
\end{conjecture}

All $\val{enum_sets}$ nonempty rank sets in $[1,8]$ pass the log-concavity
check. Among odd alternating rank sets, real-rootedness first fails at
$T=\{1,3,5\}$, where division by $x^3$ leaves $\val{quadratic}$ with discriminant $\val{discriminant}$.

\appendix

\section{Boundary Coefficients, Consecutive Ranks, and One Deleted Rank}\label{app:boundary}

\begin{proposition}[Lowest coefficient]\label{prop:lowest}
For every $k\ge 0$ and every rank set $T=\{t_1<\dots<t_q\}\subseteq[1,k]$,
\begin{align*}
  b_{|T|}(T)=\#\bigl\{&(y_1,\dots,y_q)\in\mathbb{N}^q:
  1\le y_j\le t_j,\\
  &y_{j+1}\le y_j\ \text{whenever }t_{j+1}=t_j+1\bigr\}.
\end{align*}
\end{proposition}

\begin{proof}
At the lowest degree every nonzero entry must occupy a descent in $T$.
Set $y_j=c_{t_j}$. If the next position is zero the descent is automatic;
otherwise the labels must weakly decrease across the adjacent pair.
Conversely, placing such labels on $T$ and zeros elsewhere recovers $c$.
\end{proof}

\begin{corollary}[Non-consecutive rank sets]\label{cor:lowest_nonconsec}
For every $k\ge 0$ and every rank set $T\subseteq[1,k]$ having no two consecutive
elements ($t+1\notin T$ for all $t\in T$),
\[
  b_{|T|}(T)=\prod_{t\in T}t.
\]
\end{corollary}

\begin{proof}
No adjacency constraint $t_{j+1}=t_j+1$ occurs in Proposition~\ref{prop:lowest}, so the
labels $y_j\in[1,t_j]$ vary independently.
\end{proof}

\begin{lemma}[Shifted rank-code bijection]\label{lem:shifted_block}
For all natural numbers $a$, $L$ and every set $D\subseteq[1,L-1]$, the number of
strictly positive bounded blocks $(c_{a+1},\dots,c_{a+L})$ with $1\le c_i\le i$ and
internal descent set $\{j\in[1,L-1]:c_{a+j}\ge c_{a+j+1}\}=D$ equals
\[
  \binom{a+L}{L}\,\#\{\sigma\in S_L:\mathrm{Des}(\sigma)=D\}.
\]
\end{lemma}

\begin{proof}
Start with the ordered set $[1,a+L]$. Reading right to left, choose $w_j$ as
the $c_{a+j}$th smallest remaining element and delete it. There are $a+j$
choices at this step, and recording the ranks reverses the construction.
After deleting $w_{j+1}$ exactly $c_{a+j+1}-1$ smaller elements remain.
Hence $w_j>w_{j+1}$ precisely when $c_{a+j}\ge c_{a+j+1}$.
The chosen value set has $\binom{a+L}{L}$ possibilities, and its relative
order is a permutation with the prescribed descents.
\end{proof}

\begin{proposition}[Top coefficient]\label{prop:top}
For every $k\ge 0$ and every nonempty rank set $T\subseteq[1,k]$ with $m=\max T$,
\[
  b_m(T)=\#\{\sigma\in S_m:\mathrm{Des}(\sigma)=T\mathbin{\backslash}\{m\}\}.
\]
\end{proposition}

\begin{proof}
Restrict to $C_m$ by Proposition~\ref{prop:kindep}. At degree $m$ the block is
positive throughout, so its last position necessarily descends to zero.
Apply Lemma~\ref{lem:shifted_block} with $a=0$ to the remaining descents.
\end{proof}

Next, the descent model gives a direct bijective proof of Sundaram's consecutive-rank
formula \cite[Theorem 3.7]{sundaram2021} and recovers the Bj\"orner--Stanley full-rank
case \cite[Theorem 3.2]{sundaram2021}.

\begin{proposition}[Consecutive ranks]\label{prop:interval}
For all integers $r\ge 1$, $s\ge 0$ and every $d\ge 0$, letting
$[r,r+s]=\{r,r+1,\dots,r+s\}$,
\[
  b_d([r,r+s])=
  \begin{cases}
    \binom{r+s}{d}\binom{d-1}{s}, & d\ge s+1,\\
    0, & d\le s.
  \end{cases}
\]
\end{proposition}

\begin{proof}
Put $k=r+s$. Below degree $s+1$ the support is empty. At degree
$d=s+1+j$, fix $c_r=u+1$ with $0\le u<r$. Before $r$ are zeros followed
by $j$ increasing entries from $[1,u]$. Their sorted values fit the last
$j$ positions before $r$ because $u\le r-1$. After $r$ is a weakly decreasing
$s$-tuple from $[1,u+1]$. These choices are independent and give exactly the
required descents. Stars and bars and then the hockey-stick identity give
\[
 \sum_{u=0}^{r-1}\binom uj\binom{u+s}s
 =\binom{s+j}s\sum_{u=0}^{r-1}\binom{u+s}{s+j}
 =\binom{d-1}s\binom{k}d .
\]
\end{proof}

\begin{corollary}[Full rank set]\label{cor:fullranks}
For all natural numbers $s\ge 0$ and $d\ge 0$, $b_d([1,s+1])=1$ if $d=s+1$ and
$b_d([1,s+1])=0$ otherwise; equivalently $\beta([1,s+1])(x)=x^{s+1}$.
\end{corollary}

\begin{proof}
Set $r=1$ in Proposition~\ref{prop:interval}. For $d\le s$ the coefficient is zero by the
second case. For $d\ge s+1$ it is $\binom{1+s}{d}\binom{d-1}{s}$, which equals $1$ at
$d=s+1$ and vanishes for $d>s+1$.
\end{proof}

For $1\le r<k$ Sundaram computed the homology for $[1,k]\mathbin{\backslash}\{r\}$ and found that
it is the same for $r$ and $k-r$ \cite[Theorem 4.2, Proposition 4.3]{sundaram2021}.
The descent model gives both at the level of $\beta$.

\begin{proposition}[One missing rank]\label{prop:missing}
Let $r\ge 1$, $s\ge 1$ and $k=r+s$. Then
$\beta([1,k]\mathbin{\backslash}\{r\})(x)=\binom{k}{r}x^{k-1}+\bigl(\binom{k}{r}-1\bigr)x^{k}$,
and every other coefficient is zero.
\end{proposition}

\begin{proof}
The descents before $r$ force those entries to equal one since $c_1\le1$,
and $c_r\in\{0,1\}$ also when $r=1$. After $r$ there is a weakly decreasing
positive $s$-tuple bounded by $r+1$. If $c_r=0$, all $\binom{k}{r}$ such
tuples qualify and the degree is $k-1$. If $c_r=1$, the first tail entry must
exceed one, which excludes only the all-ones tuple. The degree is then $k$.
\end{proof}

\begin{corollary}[Duality]\label{cor:duality}
For $r\ge 1$ and $s\ge 1$,
$\beta([1,r+s]\mathbin{\backslash}\{r\})=\beta([1,r+s]\mathbin{\backslash}\{s\})$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:missing} and $\binom{r+s}{r}=\binom{r+s}{s}$.
\end{proof}

\section{Zero Sets and Alternating Ranks}\label{app:alternating}

\begin{proposition}[Zero-set coefficient identity]\label{prop:zeroset_coeff}
For every $k\ge 0$, every rank set $T\subseteq[1,k]$ and every degree $d\ge 0$,
\begin{align*}
  b_d(T) &= \sum_{\substack{Z\in\mathcal{A}(k,T)\\ k-|Z|=d}}
    \prod_{(a,L)\in\mathcal{R}(k,Z)} W_T(a,L), \\
  W_T(a,L) &= \binom{a+L}{L}\,
    \#\{\sigma\in S_L:\mathrm{Des}(\sigma)=D(T,a,L)\}.
\end{align*}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:zeroset_coeff} and Theorem~\ref{thm:zeroset}]
Fix the zero set $Z$. Each nonzero run ends in a descent, including the last
run if it reaches the terminal zero. No zero initiates a descent. Thus $Z$
must be admissible, and prescribing the internal descents $D(T,a,L)$ on each
run is sufficient. The runs vary independently, with $W_T(a,L)$ choices each
by Lemma~\ref{lem:shifted_block}. Summing these products over $k-|Z|=d$ gives
the coefficient by Theorem~\ref{thm:descent}; weighting by $x^d$ gives the polynomial.
\end{proof}

\begin{proposition}[Odd alternating-rank coefficient recurrence]\label{prop:odd_coeff_rec}
For all natural numbers $m\ge 0$ and $d\ge 0$,
\[
  b_d(T^{\mathrm{odd}}_{m+1})=\sum_{\substack{j+r=m\\ 2j+1\le d}}
  \binom{2m+1}{2j+1}E_{2j+1}\,b_{d-(2j+1)}(T^{\mathrm{odd}}_r).
\]
\end{proposition}

\begin{proof}
A zero can occur only at an even position. Split after the rightmost zero
$2r$, taking $r=0$ and the empty prefix if there is none. Before the zero
is a sequence with descent set $T^{\mathrm{odd}}_r$; its terminal comparison
is already the comparison with that zero. The remaining $2j+1$ entries,
$j=m-r$, form a positive block with odd internal descents. These choices
reconstruct the sequence. By Lemma~\ref{lem:shifted_block} the block has
$\binom{2m+1}{2j+1}E_{2j+1}$ possibilities: complementing its relative
permutation exchanges down-up and up-down. Its degree contribution is $2j+1$,
including when it occupies the whole sequence.
\end{proof}

\begin{proposition}[Odd alternating-rank polynomial recurrence]\label{prop:odd_rec}
For every $m\ge 0$ and every integer $x$,
\[
  P_{m+1}(x)=\sum_{j+r=m}\binom{2m+1}{2j+1}E_{2j+1}\,x^{2j+1}\,P_r(x),
\]
with $P_0(x)=1$.
\end{proposition}

\begin{proof}
Multiply Proposition~\ref{prop:odd_coeff_rec} by $x^d$ and sum over $d\ge 0$, using
$P_0(x)=\beta(\varnothing)(x)=1$.
\end{proof}

\begin{proposition}[Even alternating ranks]\label{prop:even_rec}
For every $m\ge 0$ and every integer $x$,
\begin{align*}
  Q_{m+1}(x) &= E_{2m+2}\,x^{2m+2} \\
    &\quad + \sum_{j+r=m}\binom{2m+2}{2j+1}E_{2j+1}\,x^{2j+1}\,Q_r(x),
\end{align*}
with $Q_0(x)=1$.
\end{proposition}

\begin{proof}
A fully positive block has even internal descents, giving $E_{2m+2}$
choices by Lemma~\ref{lem:shifted_block}. Otherwise the rightmost zero has
odd position $2r+1$. Its prefix has ranks $T^{\mathrm{even}}_r$ and its
positive suffix has length $2j+1$, $j=m-r$, with odd internal descents.
The same rank code gives $\binom{2m+2}{2j+1}E_{2j+1}$ suffixes, each of
degree $2j+1$. The split is reversible, and the empty sequence gives $Q_0=1$.
\end{proof}

\begin{corollary}[Coefficient-wise Kitaev--Remmel identity]\label{cor:kitaev_coeff}
For all natural numbers $m\ge 0$ and $d\ge 0$,
\[
  b_d(T^{\mathrm{odd}}_m)=\#\{\sigma\in\mathrm{UD}_{2m}:\mathrm{mmp}^{(1,0,0,0)}(\sigma)=d\}.
\]
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:kitaev_coeff} and Theorem~\ref{thm:kitaev}]
Split an up-down permutation of length $2m+2$ at its maximum, which occupies
an even position $2j+2$. Choose the $2j+1$ letters on its left in
$\binom{2m+1}{2j+1}$ ways and arrange them in $E_{2j+1}$ up-down orders.
The remaining $2r$ letters, $r=m-j$, have any up-down order; adjoining the
maximum between the two parts always gives the required peak.
Every left entry sees the maximum, the maximum sees no larger letter, and
the statistic on the right depends only on relative order there. Consequently
the number with statistic $d$ satisfies Proposition~\ref{prop:odd_coeff_rec}
with the same unit constant polynomial for the empty permutation
\cite[Section 2.1, equation (2)]{kitaevremmel2012}. Induction identifies the
coefficients, and summing against $x^d$ gives Theorem~\ref{thm:kitaev}.
\end{proof}

\begin{corollary}[Euler secant evaluation]\label{cor:odd_eval1}
For every natural number $m\ge 0$, $P_m(1)=E_{2m}$.
\end{corollary}

\begin{proof}
Evaluate Theorem~\ref{thm:kitaev} at $x=1$:
$P_m(1)=A_{2m}(1)=\sum_{\sigma\in\mathrm{UD}_{2m}}1=E_{2m}$.
\end{proof}

\begin{corollary}[Even alternating-rank evaluation at one]\label{cor:even_eval1}
For every natural number $m\ge 0$, $Q_m(1)=(2m+1)E_{2m}$.
\end{corollary}

\begin{proof}
The empty case gives $Q_0(1)=1$. Substitute the inductive value
$(2r+1)E_{2r}$ into Proposition~\ref{prop:even_rec} at one.
Since $j+r=m$, the factor $(2r+1)\binom{2m+2}{2j+1}$ equals
$(2m+2)\binom{2m+1}{2j+1}$. By the odd recurrence and
Corollary~\ref{cor:odd_eval1}, the sum is $(2m+2)P_{m+1}(1)=(2m+2)E_{2m+2}$.
The fully positive block supplies the remaining $E_{2m+2}$.
\end{proof}

\paragraph{Generating functions.}
Let $P=\sum_{m\ge0}P_m(x)t^{2m}/(2m)!$ and
$R=\sum_{m\ge0}Q_m(x)t^{2m+1}/(2m+1)!$.
The binomial convolutions multiply exponential series. Inserting the tangent
series for the odd Euler numbers and the secant series for the even ones gives
$\partial_tP=\tan(xt)P$ and $\partial_tR=\sec(xt)+\tan(xt)R$.
The initial values are $P(0,x)=1$, $R(0,x)=0$.
Integration gives $P=\sec(xt)^{1/x}$ \cite[Theorem 1]{kitaevremmel2012};
multiplying the second equation by $1/P$ gives
$R=P\int_0^t\cos(xs)^{1/x-1}\,ds$. In particular $R(t,1)=t\sec t$.

\section*{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The source package contains \texttt{compute.py} and \texttt{subword\_\allowbreak{}math.py}
for the finite checks, table generation, and figure data, and
\texttt{records/} for the archived runs, alongside the companion Lean~4
package. Run \texttt{python3 compute.py} to regenerate and verify the cited
values in \texttt{numbers.json}.

AI systems found the identity, wrote and checked the proofs, formalized the
arithmetic in Lean, and drafted the manuscript. No human mathematician has
yet refereed the proof.

\end{document}